\documentclass[paper=a4,english,fontsize=11pt,parskip=half,abstract=true]{scrartcl}
\usepackage{babel}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[left=20mm,right=20mm,top=30mm,bottom=30mm]{geometry}
\usepackage{amsmath}
\usepackage{amsthm}
\usepackage{amssymb}
\usepackage[shortlabels]{enumitem}
\usepackage{thmtools}
\usepackage{mathtools}
\mathtoolsset{centercolon} 
\usepackage[bookmarks=true,
            pdftitle={On the length of perfect 2-codes over arbitrary alphabets},
            pdfauthor={Benjamin Sambale},
            pdfkeywords={perfect codes, Lloyd theorem, S-units, linear forms in logarithms, abc conjecture},
            pdfstartview={FitH}]{hyperref}

\newtheorem{Thm}{Theorem} 
\newtheorem{Lem}[Thm]{Lemma}
\newtheorem{Prop}[Thm]{Proposition}
\newtheorem{Cor}[Thm]{Corollary}

\theoremstyle{definition}

\newtheorem{Rem}[Thm]{Remark}
\addto\extrasenglish{}
\numberwithin{equation}{section}

\allowdisplaybreaks[1]

\renewcommand{\phi}{\varphi}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\CC}{\mathbb{C}}

\newcommand{\diag}{\operatorname{diag}}

\title{On the length of perfect $2$-codes over\\ arbitrary alphabets}
\author{Benjamin Sambale\footnote{Institut für Algebra, Zahlentheorie und Diskrete Mathematik, Leibniz Universität Hannover, Welfengarten 1, 30167 Hannover, Germany,
\href{mailto:sambale@math.uni-hannover.de}{sambale@math.uni-hannover.de}}}
\date{\today}

\begin{document}
\frenchspacing
\maketitle
\begin{abstract}\noindent
It is conjectured that there are no non-trivial perfect $2$-error-correcting codes over alphabets whose size $q$ is not a prime power. We prove this if $q$ is divisible by exactly two primes. The main tool is the distance distribution of the code with respect to a word at distance $2$ from the code. For arbitrary $q$, we show that the length of such a code is $2+kq^2/4$ for a positive integer $k$. For every fixed $k$ there are only finitely many perfect $2$-codes, and they can be determined effectively. Moreover, the $abc$ conjecture implies that perfect $2$-codes exist for only finitely many $q$. Finally, a computation based on lattice basis reduction excludes all $q$ with $6\le q\le10^7$ and all $q\ge6$ whose prime factors are at most $19$.
\end{abstract}


\section{Introduction}

A code $C$ of length $n$ over an alphabet of size $q$ is a \emph{perfect $e$-code} if the Hamming balls of radius $e$ around the code words partition the set of all words. The whole space ($e=0$), a single word of length $n\le e$, and the binary repetition code of odd length $2e+1$ are perfect for trivial reasons. A necessary condition is the sphere packing condition $\lvert C\rvert\sum_{i=0}^e\binom{n}{i}(q-1)^i=q^n$. A much stronger one is Lloyd's theorem, which says that the Lloyd polynomial of degree $e$ has $e$ distinct integer roots in $\{1,\ldots,n\}$. It was proved by Lloyd~\cite{Lloyd} for binary codes, and for arbitrary $q$ independently by Bassalygo, Delsarte and Lenstra~\cite{Lenstra}. Parameters $(n,q,e)$ satisfying both conditions are called admissible.

\emph{Prime powers.} If $q$ is a prime power, the parameters of all non-trivial perfect codes were determined by Tietäväinen~\cite{Tietavainen} and, independently, Zinoviev and Leontiev~\cite{ZinovievLeontiev}: they are the parameters of the Hamming codes ($e=1$, $n=(q^m-1)/(q-1)$) and of the two Golay codes, $(n,q,e)=(11,3,2)$ and $(23,2,3)$.

\emph{Non-prime powers, $e\ge3$.} Here no non-trivial perfect codes exist. Reuvers~\cite{Reuvers} excluded $e=3,4,5$, Best~\cite{Best} excluded $e=7$ and $e\ge9$, and Hong~\cite{Hong} excluded $e=6,8$.

\emph{Non-prime powers, $e=1$.} This case is wide open, see Heden's survey~\cite{Heden} and the list of open problems in Potapov's recent book~\cite{Potapov}. The admissible lengths include $n=(q^m-1)/(q-1)$ for every $q$. Lenstra~\cite{Lenstra} showed that there are no non-trivial perfect group codes over non-prime-power alphabets. Golomb and Posner~\cite{GolombPosner} excluded $(n,q)=(7,6)$ via the non-existence of two orthogonal Latin squares of order~$6$, and Heden and Roos~\cite{HedenRoos} proved a $p$-adic necessary condition which excludes, for example, $(n,q)=(19,6)$.

\emph{Non-prime powers, $e=2$.} No admissible parameter set is known, and it is conjectured that none exists. Reuvers~\cite{Reuvers} proved that there are only finitely many perfect $2$-codes for fixed $q$ (see also~\cite{Cazorla}), and excluded $q\in\{6,15,21,22,26,30,35\}$ as well as several congruence families of the form $q=2^\alpha p^\beta$ and $q=p_1^\alpha p_2^\beta$ (as summarized in~\cite{Bennett}). Van Lint~\cite{vanLint} excluded $q=10$, and Bassalygo, Zinoviev, Leontiev and Feldman~\cite{Bassalygo} excluded $q=2^\alpha3^\beta$. Cazorla García~\cite{Cazorla} excluded further values $q\le600$ by solving Ramanujan--Nagell equations via Mordell curves. Bennett~\cite{Bennett} excluded all $q=2^\alpha p^\beta$ with $p$ prime and $\alpha\le20$ and all $q$ with largest prime factor at most $13$. He also proved that there are only finitely many perfect $2$-codes with $q=2^\alpha p^\beta$, and more generally with $q=q_0p^\beta$ where the largest prime factor of $q_0$ is bounded. Combining these results, $q=201=3\cdot67$ is the smallest alphabet size not covered.

\emph{Results.} Throughout, $r_1<r_2$ denote the Lloyd roots of a perfect $2$-code of length $n\ge3$ over an alphabet of size $q$, and $\delta:=r_2-r_1$. The starting point is the observation that the integrality of $n$ carries much more information than has been used so far:
\begin{itemize}
\item There is a positive integer $k$ such that $\delta^2=k(q-1)+1$ and $n=2+kq^2/4$ (\autoref{propk}). In particular, $q\le\delta^2$ and $n\ge2+q^2/4$.
\item For every odd prime $\ell\mid q$ we have $v_\ell(r_1r_2)=v_\ell(k-K(q))$, where $K(x)=-8-32x-120x^2-480x^3-\cdots$ is an explicit power series with integer coefficients built from the Schröder--Hipparchus numbers (\autoref{propK}). The same holds for $\ell=2$ if $4\mid q$, up to a factor~$4$. In particular, every prime $\ell>2$ dividing $r_1r_2$ divides $k+8$.
\item If $q$ is odd or divisible by $4$, there is a prime power $\ell^a\parallel q$ with $v_\ell(k-K(q))>2a$, and even $>4a$ if $q\ge1923$ (\autoref{thmlevels} and \autoref{corlevels}). For $q=2^\alpha p^\beta$ with $\alpha\ge2$ and $p^\gamma\parallel r_1r_2$, the case $\ell=p$ is the bound $\gamma\ge2\beta+1$ of~\cite[Proposition~3.3]{Bennett}. If $q\equiv2\pmod{4}$, the same holds for an odd prime $\ell$ unless $r_1r_2$ is divisible by a large power of~$2$.
\item For a word $x$ at distance $2$ from the code, the numbers of code words at given distance from $x$ are integers. This gives information at the primes not dividing $q$, which are invisible to Lloyd's theorem and to the sphere packing condition: every prime divisor of $\delta$ divides $q$, and a prime $\ell\ge5$ dividing $\delta$ divides neither $r_1r_2$ nor $k+8$ (\autoref{thmrad}). Thus $r_1$, $\delta$ and $r_2=r_1+\delta$ are $2q$-units whose prime factors $\ell\ge5$ are pairwise distinct.
\item As a consequence, there is no perfect $2$-code if $q$ has exactly two prime factors (\autoref{thmtwo}). Previously this was known for $q=2^\alpha3^\beta$~\cite{Bassalygo}, for $q=2^\alpha p^\beta$ with $\alpha\le20$~\cite{Bennett} and for some congruence classes~\cite{Reuvers}, while no method was available for two large prime factors.
\item If $q$ has exactly three prime factors and they are all at least $5$, then $r_1$, $r_2$ and $\delta$ are, up to a factor $2$, powers of the three primes, and $q$, $k$ and the exponents are tied by explicit congruences (\autoref{propthree}).
\end{itemize}
From this we derive several finiteness results. Lower bounds for linear forms in logarithms bound $\log(kq)$ explicitly in terms of the primes dividing $r_1r_2$, whose odd members all divide $\gcd(q,k+8)$ (\autoref{thmuniform}). Consequently $\log(kq)<c_\varepsilon\gcd(q,k+8)^\varepsilon$ for every $\varepsilon>0$, and in particular $q<\exp(c_\varepsilon(k+8)^\varepsilon)$ (\autoref{coruniform}). This bounds $q$ in terms of $k$. Hence for every fixed $k$, equivalently for every fixed ratio $4(n-2)/q^2$, there are only finitely many perfect $2$-codes, and they can be determined effectively (\autoref{thmfixk}). A computation based on this shows that $k>400$, that is, $n>100q^2+2$, for every perfect $2$-code with $q\ge4$ (\autoref{thmsmallk}). Every perfect $2$-code yields an $abc$ triple with $c\gg\operatorname{rad}(abc)^{3/2}$, so the $abc$ conjecture implies that perfect $2$-codes exist for only finitely many $q$ (\autoref{thmabc}). Unconditionally, finiteness over all $q$ is open, and we explain where the arguments stop (\autoref{remobstruction}).

On the computational side, the Lloyd roots are two $S$-units, $S$ the set of primes dividing $2q$, which are very close to each other. For fixed $q$ this leads to linear forms in logarithms, which we bound with Matveev's theorem and reduce with the LLL algorithm. The resulting algorithm decides a given $q\le10^7$ in a few milliseconds on average and in less than two seconds in every case. We show that there is no perfect $2$-code of length $n\ge3$ for $6\le q\le10^7$ (\autoref{allq}) and for any $q\ge6$ whose prime factors are at most $19$ (\autoref{thmsmooth}).

\emph{Remarks on~\cite{Cazorla} and~\cite{Bennett}.} Cazorla García~\cite{Cazorla} counts $172$ new values of $q$. According to Bennett's summary of~\cite{Reuvers}, at least $36$ of them (for instance $14,20,34,50,55$) satisfy one of Reuvers' congruence conditions, and Theorem~3 of~\cite{Cazorla} is Reuvers' finiteness theorem. In~\cite{Bennett}, Theorems~2 to~5 need the hypothesis $n\ge3$, since a single word of length at most $2$ is a perfect $2$-code for every $q$, and Theorem~4 also needs $q\ge6$, because of the ternary Golay code and the binary repetition code of length~$5$. In the proof of Theorem~4, inequality~(11) of~\cite{Bennett} should read $(qd)^{1/2}<6^{1/2}y^{1/2}/(x-y)$ instead of $qd^{1/2}<6^{1/2}y^{1/2}/(x-y)$. With the correct inequality, further cases survive, among them those leading to $q=39,120,363,1092$, which are excluded only by the integrality of $n$. Moreover, the coprime pairs of $13$-smooth numbers $x>y$ with $x-y<y^{1/2}$ number $598$ ($564$ of them with the valuation bounds stated in~\cite[Theorem~6]{Bennett}) rather than $605$ ($571$). Theorem~4 of~\cite{Bennett} remains true, and \autoref{thmsmooth} extends it from $13$ to $19$. In the proof of~\cite[Proposition~3.3]{Bennett}, the case $\gamma=2\beta$ with $\omega\ge2$ is not covered, since the congruences modulo $16$ do not force $\omega=1$ there. It can be settled by the argument given there for $\omega=1$, using $2^\omega<p^\beta$. Finally, the Hensel lifting described in Section~3.5.1 of~\cite{Bennett} needs the iteration explained in Section~3.5.2, since for many $\gamma$, among them the extreme case $\gamma=5039$ treated there, no number $2^j\cdot100$ lies between $23\gamma$ and $33\gamma$.

\section{Preliminaries}\label{secprelim}

Let $f(n,q):=1+n(q-1)+\binom{n}{2}(q-1)^2$ be the size of a Hamming ball of radius~$2$. Suppose that there is a perfect $2$-code of length $n\ge3$ over an alphabet of size $q$, and let $S$ be the set of primes dividing $2q$. We keep this notation throughout. By the sphere packing condition, $f(n,q)$ divides $q^n$. The Lloyd polynomial of degree $2$, normalized to be monic, is
\[x^2-\Bigl(\Bigl(2-\frac2q\Bigr)(n-2)+3\Bigr)x+\frac{2f(n,q)}{q^2}\]
(see~\cite[(2)]{Bennett}), and by Lloyd's theorem it has integer roots $1\le r_1<r_2\le n$. Hence
\begin{align}
r_1+r_2&=\Bigl(2-\frac2q\Bigr)(n-2)+3,\label{eqsum}\\
r_1r_2&=\frac{2f(n,q)}{q^2}.\label{eqprod}
\end{align}
In particular, $r_1$ and $r_2$ are $S$-units. Since $q(r_1+r_2)-1=2n(q-1)+3-q$, a direct computation gives $(q(r_1+r_2)-1)^2+8-(q-3)^2=8f(n,q)=4q^2r_1r_2$, which simplifies to the equation
\begin{equation}\label{eqreuvers}
q(r_2-r_1)^2=2(r_1+r_2)+q-6
\end{equation}
of Reuvers~\cite{Reuvers} (see~\cite[(5)]{Bennett}).

\begin{Lem}\label{param}
Let $\delta:=r_2-r_1$. Then
\[4r_1=q\delta^2-2\delta-q+6,\qquad 4r_2=q\delta^2+2\delta-q+6,\qquad q(\delta^2-1)=2(r_1+r_2)-6.\]
Moreover, $\delta\ge2$.
\end{Lem}
\begin{proof}
Substituting $r_1+r_2=2r_1+\delta=2r_2-\delta$ in \eqref{eqreuvers} gives the first two identities, and the third is \eqref{eqreuvers} rearranged. If $\delta=1$, the third identity gives $r_1+r_2=3$, and then \eqref{eqsum} yields $n=2$.
\end{proof}

For $n=2$, the Lloyd polynomial is $x^2-3x+2$, so the assumption $n\ge3$ is needed for $\delta\ge2$. We also need the following inequality of Bennett.

\begin{Prop}[{\cite[Proposition~2.1]{Bennett}}]\label{propbennett}
If $q\ge6$, then $0<r_2-r_1<(6r_1/q)^{1/2}$.
\end{Prop}

\section{The length and the Lloyd roots}\label{seclength}

\begin{Prop}\label{propk}
There is a positive integer $k$ such that
\[\delta^2=k(q-1)+1,\qquad n=2+\frac{kq^2}{4},\qquad 4r_1=kq(q-1)-2\delta+6,\qquad 4r_2=kq(q-1)+2\delta+6.\]
In particular, $q\le\delta^2$ and $n\ge2+q^2/4$, and $4\mid k$ if $q$ is odd.
\end{Prop}
\begin{proof}
By \autoref{param}, $r_1+r_2-3=q(\delta^2-1)/2$, and by \eqref{eqsum}, $r_1+r_2-3=2(q-1)(n-2)/q$. Hence
\[n-2=\frac{q^2(\delta^2-1)}{4(q-1)}.\]
Since $n$ is an integer and $\gcd(q^2,q-1)=1$, the number $k:=(\delta^2-1)/(q-1)$ is an integer, and it is positive since $\delta\ge2$. This gives the first two identities, and the other two follow from \autoref{param} with $q(\delta^2-1)=kq(q-1)$. If $q$ is odd, then $kq^2/4\in\ZZ$ forces $4\mid k$.
\end{proof}

For the ternary Golay code, $(q,\delta,k,n)=(3,3,4,11)$, and for the binary repetition code of length~$5$, $(q,\delta,k,n)=(2,2,3,5)$. The other known solutions of \eqref{eqreuvers} with $S$-units $r_1,r_2$ (see~\cite[(6)]{Bennett}) violate \autoref{propk}: the triples $(q,r_1,r_2)=\bigl((3^t-3)/2,3^t-3,3^t\bigr)$ with $t\ge3$ have $\delta=3$ and $q-1\nmid8$, and $(q,r_1,r_2)=(10,8,10)$ has $\delta=2$ and $9\nmid3$.

Let $S(x)=\sum_{i\ge1}C_ix^i=x+x^2+3x^3+11x^4+\cdots$ be the generating function of the Schröder--Hipparchus numbers $C_i$, so that $4S(x)=1+x-\sqrt{1-6x+x^2}$ (see~\cite{Bennett}). Let $s(x):=4\sum_{i\ge0}C_{i+2}x^i=4+12x+44x^2+180x^3+\cdots$ and
\[K(x):=\frac{2s(x)}{x-1}=-2s(x)\sum_{i\ge0}x^i=-8-32x-120x^2-480x^3-2056x^4-\cdots\in\ZZ[[x]].\]
For a prime $\ell\mid q$ the series $K(q)$ converges in $\ZZ_\ell$. For $T\ge1$ let $K_T(q)\in\ZZ$ be the sum of its first $T$ terms. Then $K_T(q)<0$, and $K(q)\equiv K_T(q)\pmod{q^T}$ in $\ZZ_\ell$.

\begin{Prop}\label{propK}
We have $v_\ell(r_1r_2)=v_\ell(k-K(q))$ for every odd prime $\ell\mid q$, and $v_2(4r_1r_2)=v_2(k-K(q))$ if $4\mid q$. Consequently,
\[r_1r_2=2\prod_{\ell\mid q}\ell^{v_\ell(k-K(q))}\quad\text{if $q$ is odd},\qquad 4r_1r_2=\prod_{\ell\mid q}\ell^{v_\ell(k-K(q))}\quad\text{if }4\mid q.\]
\end{Prop}
\begin{proof}
Multiplying the formulas for $4r_1$ and $4r_2$ in \autoref{propk} and using $\delta^2=k(q-1)+1$ gives
\begin{equation}\label{eqprodk}
16r_1r_2=q^2(q-1)^2k^2+4(q-1)(3q-1)k+32.
\end{equation}
As a polynomial in $k$, the right-hand side has discriminant $16(q-1)^2d$ with $d:=q^2-6q+1$. Let $\ell\mid q$. The series $w:=1+q-4S(q)=1-3q-q^2s(q)$ converges in $\ZZ_\ell$ and satisfies $w^2=d$. Hence the two roots of the polynomial are
\[\kappa_\pm=\frac{2(1-3q\pm w)}{q^2(q-1)},\qquad\kappa_-=\frac{2q^2s(q)}{q^2(q-1)}=K(q),\qquad\kappa_+=\frac{2(2-6q-q^2s(q))}{q^2(q-1)}.\]
Since $2-6q-q^2s(q)$ is twice an $\ell$-adic unit, $v_\ell(\kappa_+)=v_\ell(4)-2v_\ell(q)$. This is negative if $\ell$ is odd or if $4\mid q$, so $v_\ell(k-\kappa_+)=v_\ell(\kappa_+)$. From $16r_1r_2=q^2(q-1)^2(k-\kappa_+)(k-\kappa_-)$ we get $v_\ell(16r_1r_2)=v_\ell(4)+v_\ell(k-K(q))$, which is the claim. The product formulas follow, because $r_1,r_2$ are $S$-units, and $v_2(r_1r_2)=1$ for odd $q$, since $f(n,q)=q^2r_1r_2/2$ divides $q^n$.
\end{proof}

If $q\equiv2\pmod{4}$, then $\kappa_+$ is a $2$-adic unit, and the same computation gives $v_2(4r_1r_2)=v_2(k-\kappa_+)+v_2(k-K(q))$. Since $K(q)\equiv0\pmod{8}$, this equals $v_2(k-K(q))$ if $k$ is even and $v_2(k-\kappa_+)$ if $k$ is odd.

For the ternary Golay code ($q=3$, $k=4$), the partial sums of $k-K(3)=12+96+1080+12960+\cdots$ have $3$-adic valuation $1,3,3,3,\ldots$, in accordance with $v_3(r_1r_2)=v_3(54)=3$.

\begin{Cor}\label{corval}
Let $\ell$ be an odd prime, $a:=v_\ell(q)$ and $b:=v_\ell(k+8)$. Then $\ell\mid r_1r_2$ if and only if $a\ge1$ and $b\ge1$. In this case:
\begin{enumerate}[(a)]
\item\label{valunb} If $a\ne b$, then $v_\ell(r_1r_2)=\min\{a,b\}$.
\item\label{valbal} If $a=b$, then $v_\ell(r_1r_2)\ge a$, with equality unless $\ell^{a+1}\mid k+8+32q$.
\end{enumerate}
\end{Cor}
\begin{proof}
If $\ell\nmid q$, then $\ell\nmid r_1r_2$, since $r_1,r_2$ are $S$-units. Let $a\ge1$. Since $K(q)\equiv-8-32q\pmod{q^2}$, \autoref{propK} gives $v_\ell(r_1r_2)=v_\ell\bigl(k+8+32q+q^2z\bigr)$ for some $z\in\ZZ_\ell$, and $v_\ell(32q)=a<2a\le v_\ell(q^2z)$. All claims follow from this.
\end{proof}

In particular, every odd prime dividing $r_1r_2$ divides $\gcd(q,k+8)$. The Schröder--Hipparchus numbers also appear in~\cite[Proposition~3.5]{Bennett}, for the following reason. If $\ell^\gamma\parallel r_2$ for an odd prime $\ell\mid q$, then \eqref{eqreuvers} can be written as $qr_1^2-2r_1+6-q=r_2\bigl(2+q(2r_1-r_2)\bigr)$, and Hensel's lemma shows that $r_1\equiv\theta\pmod{\ell^\gamma}$, where $\theta=(1-w)/q=3+4\sum_{i\ge1}C_{i+1}q^i$ is the root of $qX^2-2X+6-q$ in $\ZZ_\ell$ with $\theta\equiv3\pmod{\ell}$. Since \eqref{eqreuvers} is symmetric in $r_1$ and $r_2$, likewise $r_2\equiv\theta\pmod{\ell^\gamma}$ if $\ell^\gamma\parallel r_1$. For $q=2^\alpha p^\beta$ and $\ell=p$, this is Bennett's congruence for $2^\kappa$, even modulo $p^\gamma$ instead of $p^{\lfloor\gamma/\beta\rfloor\beta}$.

\begin{Thm}\label{thmlevels}
Let $T\ge1$. Let $u$ be the largest odd divisor of $r_1r_2$ if $4\nmid q$, and $u:=4r_1r_2$ if $4\mid q$. If $u>k+\lvert K_T(q)\rvert$, then there is a prime $\ell\mid q$ with $v_\ell(k-K(q))>T\,v_\ell(q)$, and $\ell$ is odd unless $4\mid q$.
\end{Thm}
\begin{proof}
Let $L$ be the set of odd primes dividing $q$, together with $2$ if $4\mid q$. By \autoref{propK}, $u=\prod_{\ell\in L}\ell^{v_\ell(k-K(q))}$. Suppose that $v_\ell(k-K(q))\le Tv_\ell(q)$ for all $\ell\in L$. Since $K(q)\equiv K_T(q)\pmod{q^T}$, this gives $\ell^{v_\ell(k-K(q))}\mid k-K_T(q)$ for all $\ell\in L$. Hence $u$ divides the positive integer $k-K_T(q)=k+\lvert K_T(q)\rvert$, a contradiction.
\end{proof}

\begin{Cor}\label{corlevels}\hfill
\begin{enumerate}[(a)]
\item\label{levelsa} Let $q\ge5$ be odd or divisible by $4$. There is a prime power $\ell^a\parallel q$ with $v_\ell(k-K(q))>Ta$ for $T=2$, for $T=3$ if $q\ge24$, and for $T=4$ if $q\ge1923$.
\item\label{levelsb} Let $q\equiv2\pmod{4}$ and $T\ge1$. If $v_\ell(r_1r_2)\le Tv_\ell(q)$ for all odd primes $\ell$, then
\[2^{v_2(r_1r_2)}>\frac{k^2q^2(q-1)^2}{16\,(k+\lvert K_T(q)\rvert)}.\]
\end{enumerate}
\end{Cor}
\begin{proof}
By \eqref{eqprodk}, $16r_1r_2>k^2q^2(q-1)^2$. If $q$ is odd, then $u=r_1r_2/2>k^2q^2(q-1)^2/32$, and if $4\mid q$, then $u=4r_1r_2>k^2q^2(q-1)^2/4$. Using $4\mid k$ for odd $q$, $\lvert K_2(q)\rvert=8+32q$, $\lvert K_3(q)\rvert=8+32q+120q^2$ and $\lvert K_4(q)\rvert=\lvert K_3(q)\rvert+480q^3$, one checks that $u>k+\lvert K_T(q)\rvert$ in the stated ranges (the difference of the two sides increases with $k\ge1$), and \ref{levelsa} follows from \autoref{thmlevels}. For \ref{levelsb}, \autoref{thmlevels} gives $u\le k+\lvert K_T(q)\rvert$, and $r_1r_2=2^{v_2(r_1r_2)}u$.
\end{proof}

For $q=2^\alpha p^\beta$ with $\alpha\ge2$ and Lloyd roots $2^\kappa$ and $p^\gamma$, \autoref{propK} gives $v_2(k-K(q))=\kappa+2$ and $v_p(k-K(q))=\gamma$. Hence the case $T=2$ of \autoref{corlevels}\ref{levelsa} says that $\kappa+2>2\alpha$ or $\gamma>2\beta$. The second alternative is the bound $\gamma\ge2\beta+1$ of~\cite[Proposition~3.3]{Bennett}.

\section{Words at distance two}\label{secdist}

Let $C$ be a perfect $2$-code of length $n\ge3$ over an alphabet of size $q$, and let $f:=f(n,q)$, so that $\lvert C\rvert=q^n/f$. For a word $x$ let $F_x(z):=\sum_{c\in C}z^{d(x,c)}$, where $d$ is the Hamming distance, and let $\mu:=1+(q-1)z$ and $\nu:=1-z$.

\begin{Lem}\label{lemouter}
For every word $x$ there are $s_1,s_2\in\CC$ with
\[f\,F_x(z)=\mu^n+s_1\mu^{n-r_1}\nu^{r_1}+s_2\mu^{n-r_2}\nu^{r_2}.\]
If $x$ has distance $2$ from $C$, then $s_1=-r_2/\delta$ and $s_2=r_1/\delta$.
\end{Lem}
\begin{proof}
Identify the alphabet with $\ZZ/q\ZZ$, let $\zeta:=e^{2\pi i/q}$, and for $y\in(\ZZ/q\ZZ)^n$ let $\hat C(y):=\sum_{c\in C}\zeta^{c\cdot y}$ and $\operatorname{wt}(y)$ the Hamming weight of $y$. A direct computation gives $\sum_u\zeta^{\pm u\cdot y}z^{\operatorname{wt}(u)}=\mu^{n-\operatorname{wt}(y)}\nu^{\operatorname{wt}(y)}$, and Fourier inversion applied to the characteristic function of $C-x$ yields
\[F_x(z)=q^{-n}\sum_y\zeta^{-x\cdot y}\hat C(y)\,\mu^{n-\operatorname{wt}(y)}\nu^{\operatorname{wt}(y)}.\]
Let $B$ be the Hamming ball of radius $2$ around $0$. Then $\sum_{b\in B}\zeta^{b\cdot y}=\Psi(\operatorname{wt}(y))$, where $\Psi(w)$ is the sum of the coefficients of $z^0,z^1,z^2$ in $\mu^{n-w}\nu^w$. As a polynomial in $w$, $\Psi$ has leading coefficient $q^2/2$ and constant term $f$, and a comparison of coefficients shows that $\Psi$ is $q^2/2$ times the Lloyd polynomial of \autoref{secprelim}, so its roots are $r_1$ and $r_2$. Since every word is uniquely of the form $c+b$ with $c\in C$ and $b\in B$, we have $\hat C(y)\Psi(\operatorname{wt}(y))=0$ for $y\ne0$. Hence $\hat C(y)=0$ unless $\operatorname{wt}(y)\in\{0,r_1,r_2\}$, and $\hat C(0)=q^n/f$ gives the first claim. If $x$ has distance $2$ from $C$, the coefficients of $z^0$ and $z^1$ in $F_x$ vanish. Since the coefficient of $z$ in $\mu^{n-r}\nu^r$ is $n(q-1)-qr$, this gives $1+s_1+s_2=0$ and $n(q-1)(1+s_1+s_2)-q(s_1r_1+s_2r_2)=0$, hence $s_1+s_2=-1$ and $s_1r_1+s_2r_2=0$, which is the second claim.
\end{proof}

\begin{Thm}\label{thmrad}
Every prime divisor of $\delta$ divides $q$. Moreover, $\delta$ is odd unless $q\equiv2\pmod{4}$, and a prime $\ell\ge5$ dividing $\delta$ divides neither $r_1r_2$ nor $k+8$.
\end{Thm}
\begin{proof}
Let $\ell$ be a prime not dividing $q$, let $\ZZ_{(\ell)}$ be the ring of rational numbers whose denominator is not divisible by $\ell$, and let $x$ be a word at distance $2$ from $C$ (every word at distance $2$ from a code word has this property). Since $\mu=\nu+qz$, we have $\mu^{n-m}\nu^m=\sum_jq^j\binom{n-m}{j}z^j\nu^{n-j}$, so \autoref{lemouter} gives
\[f\,F_x(z)=\sum_{j=0}^nq^jD_jz^j\nu^{n-j},\qquad D_j:=\binom nj+\frac1\delta\Bigl(r_1\binom{n-r_2}j-r_2\binom{n-r_1}j\Bigr).\]
The lowest term of $z^j\nu^{n-j}$ is $z^j$, so these polynomials form a basis of the $\ZZ_{(\ell)}$-module of polynomials of degree at most $n$ with coefficients in $\ZZ_{(\ell)}$. Since $F_x$ has integer coefficients and $\ell\nmid qf$, it follows that $D_j\in\ZZ_{(\ell)}$ for all $j$. Now
\[\sum_j\Bigl(r_1\binom{n-r_2}j-r_2\binom{n-r_1}j\Bigr)z^j=(1+z)^{n-r_2}\bigl(r_1-r_2(1+z)^\delta\bigr).\]
The coefficients of $r_1-r_2(1+z)^\delta$ are $r_1-r_2=-\delta$ and $-r_2\binom\delta i$ for $1\le i\le\delta$, so its content is $\gcd(\delta,r_2)=\gcd(\delta,r_1)$. By Gauss's lemma, the polynomial above has the same content. Hence $D_j\in\ZZ_{(\ell)}$ for all $j$ implies $v_\ell(\delta)\le\min\{v_\ell(r_1),v_\ell(r_2)\}$. Since $r_1$ and $r_2$ are $S$-units, this gives $\ell\nmid\delta$ if $\ell$ is odd. If $\ell=2$, then $q$ is odd and one of the roots is odd by \autoref{propK}, so again $\ell\nmid\delta$.

If $4\mid q$, then $2\delta=kq(q-1)+6-4r_1\equiv2\pmod{4}$ by \autoref{propk}. Finally, if a prime $\ell\ge5$ divides $q$ and $r_1$, then $4r_1\equiv6-2\delta\pmod{\ell}$ by \autoref{propk}, so $\delta\equiv3\pmod{\ell}$, and similarly $\delta\equiv-3\pmod{\ell}$ if $\ell$ divides $q$ and $r_2$. The last claim follows with \autoref{corval}.
\end{proof}

The ternary Golay code, with $(r_1,r_2)=(6,9)$ and $\delta=q=3$, shows that the condition $\ell\ge5$ in \autoref{thmrad} cannot be weakened to $\ell\ge3$. By \autoref{thmrad}, the three numbers $r_1$, $\delta$ and $r_2=r_1+\delta$ are $2q$-units, and their prime factors $\ell\ge5$ are pairwise distinct, since a prime $\ell\ge5$ dividing both roots divides $r_1+r_2-kq(q-1)/2=3$ (\autoref{propk}). Moreover, every prime divisor of $\delta$ divides $k-1$, since $\delta^2=kq-(k-1)$. Thus the primes $\ell\ge5$ of $q$ fall into four classes: those dividing $r_1$, those dividing $r_2$, those dividing $\delta$, and those dividing none of them.

\begin{Thm}\label{thmtwo}
If $q$ has exactly two prime divisors, then there is no perfect $2$-code of length $n\ge3$ over an alphabet of size $q$.
\end{Thm}
\begin{proof}
Let $\ell<P$ be the prime divisors of $q$. If $\{\ell,P\}=\{2,3\}$, the claim is the theorem of~\cite{Bassalygo}. Hence $P\ge5$, and by \autoref{allq} we may assume $q>25$. Let $g:=\gcd(r_1,r_2)$. Then $g$ divides $\delta$ and, by \autoref{param}, $q-6$. By \autoref{propk}, $\delta\le\sqrt{kq}$ and therefore $4r_1\ge kq(q-1)-2\sqrt{kq}>\frac45kq(q-1)$. Hence $r_1>kq(q-1)/5>2q$ and $\delta<r_1/2$. In particular, $1<r_2/r_1<3/2$.

We first note the following. Suppose that $\delta=p^s$ for a prime $p$ and that $\delta$ divides $q-6$, say $q-6=p^sc$. Since $q\le\delta^2$ by \autoref{propk}, we have $c<p^s$. Since $q-1=5+p^sc$ divides $\delta^2-1$ and $c^2(\delta^2-1)\equiv25-c^2\pmod{q-1}$, also $q-1$ divides $25-c^2$. As $\lvert25-c^2\rvert<5+p^sc$ (use $c<p^s$ if $c>5$, and $p^sc=q-6\ge20$ if $c\le5$), we get $c=5$. Hence $q=6+5p^s$, $k=(\delta^2-1)/(q-1)=(p^s-1)/5$, and \autoref{propk} gives
\[4r_1=p^s\bigl(5p^{2s}+6p^s-7\bigr),\qquad4r_2=p^s\bigl(5p^{2s}+6p^s-3\bigr).\tag{$*$}\]

Let $q=2P^\beta$. Then $P\nmid g$, since $P\nmid q-6$. If $P\nmid r_1r_2$, both roots are powers of $2$, contradicting $1<r_2/r_1<3/2$. Hence the roots are $2^aP^u$ and $2^b$ with $u\ge1$. By \autoref{thmrad}, $P\nmid\delta$, so $\delta$ is a power of $2$. If $a=b$, then $r_2/r_1=P^{\pm u}$, which is not in $(1,3/2)$. If $a>b$, the odd part $2^{a-b}P^u-1>1$ of $\delta$ is coprime to $2P$, which is impossible. Hence $a<b$, the odd part $\lvert P^u-2^{b-a}\rvert$ of $\delta$ equals $1$, and $\delta=2^a=g$ divides $q-6$. By $(*)$ with $p=2$, the numbers $4r_1/2^a$ and $4r_2/2^a$ are odd and larger than $1$. This contradicts $4\cdot2^b\in\{4r_1,4r_2\}$.

Now let $q$ be odd or divisible by $4$. Then every prime divisor of $g$ divides $q$ (if $q$ is odd, $v_2(r_1r_2)=1$ by \autoref{propK}) and hence divides $r_1+r_2-kq(q-1)/2=3$ (\autoref{propk}). Thus $g$ is a power of $3$, and $g=1$ unless $\ell=3$. If $\ell\ne3$, a prime $p\mid\delta$ satisfies $p\in\{\ell,P\}$ by \autoref{thmrad}, and $p\ne2$. Hence $p\ge5$ does not divide $r_1r_2$, so the roots are coprime $\{2,m\}$-units for the prime $m\in\{\ell,P\}\setminus\{p\}$. If $q$ is odd, $v_2(r_1r_2)=1$ by \autoref{propK}, and the root not divisible by $m$ is at most $2$. If $4\mid q$, then $m=2$ and one root equals $1$. Both contradict $r_1>2q$.

It remains to consider $q=3^\alpha P^\beta$. If $P$ divides neither root, the roots are $\{2,3\}$-units with $v_2(r_1r_2)=1$, so $r_2/r_1=2^{\pm1}3^j$ for some $j\in\ZZ$, which is not in the interval $(1,3/2)$. Hence $P$ divides exactly one root, the roots are $R:=2^{e_1}3^x$ and $R':=2^{e_2}3^{x'}P^u$ with $e_1+e_2=1$ and $u\ge1$, and $P\nmid\delta$. By \autoref{thmrad}, $\delta=3^s$ for some $s\ge1$. If $x=x'$, then $r_2/r_1\in\{2P^u,P^u/2\}^{\pm1}$, which is not in $(1,3/2)$. Hence $x\ne x'$, $s=\min\{x,x'\}$, and $\delta=3^s$ divides $g$ and therefore $q-6$. Since $R>2q>2(q-6)$, we have $x>x'=s$. If $\alpha\ge2$, then $9\nmid q-6$, so $\delta=3$ and $q\le\delta^2=9$, a contradiction. Let $\alpha=1$. By $(*)$ with $p=3$, $v_3(r_1)=s$ and $v_3(r_2)=s+1$, since $5\cdot3^{2s}+6\cdot3^s-7\equiv2\pmod{3}$ and $5\cdot3^{2s}+6\cdot3^s-3=3(5\cdot3^{2s-1}+2\cdot3^s-1)$. Hence $R=r_2$ and $5\cdot3^{2s-1}+2\cdot3^s-1=2^{e_1+2}\le8$, since $e_1\le1$. This is impossible, as the left-hand side is at least $20$.
\end{proof}

The first case not covered by \autoref{thmtwo} is that of three prime divisors. For an odd prime $\ell\mid q$ let $\theta=3+4\sum_{i\ge1}C_{i+1}q^i\in\ZZ_\ell$ be the root of $qX^2-2X+6-q$ with $\theta\equiv3\pmod{\ell}$, as in \autoref{seclength}.

\begin{Prop}\label{propthree}
Let $q=\ell_1^{a_1}\ell_2^{a_2}\ell_3^{a_3}$ with distinct primes $\ell_1,\ell_2,\ell_3\ge5$ and $a_1,a_2,a_3\ge1$. After renumbering the primes, there are $e_1,e_2\in\{0,1\}$ with $e_1+e_2=1$ and integers $u_1>a_1$, $u_2>a_2$ and $w>a_3/2$ such that
\[r_1=2^{e_1}\ell_1^{u_1},\qquad r_2=2^{e_2}\ell_2^{u_2},\qquad\delta=\ell_3^w.\]
Moreover, with $m:=\ell_1^{a_1}\ell_2^{a_2}$ the following holds:
\begin{enumerate}[(a)]
\item\label{threea} $v_{\ell_1}(\delta-\theta)=u_1$ and $v_{\ell_2}(\delta+\theta)=u_2$. In particular, $v_{\ell_1}(\delta-3)=a_1$ and $v_{\ell_2}(\delta+3)=a_2$.
\item\label{threeb} $v_{\ell_i}(k+8)=a_i$ and $\ell_i^{a_i+1}\mid k+8+32q$ for $i=1,2$.
\item\label{threec} $k=1+t\ell_3^{a_3}$ for a positive integer $t$ not divisible by $\ell_3$, and $\ell_3^{2w-a_3}=t(q-1)+m$.
\end{enumerate}
\end{Prop}
\begin{proof}
Since $q$ is odd, \autoref{propK} gives $v_2(r_1r_2)=1$, so $r_i=2^{e_i}R_i$ with $e_1+e_2=1$ and positive integers $R_1,R_2$ whose prime divisors lie in $\{\ell_1,\ell_2,\ell_3\}$. By \autoref{thmrad}, the same holds for $\delta$, and no prime divides both $\delta$ and $R_1R_2$. Moreover, $R_1$ and $R_2$ are coprime, since a prime $\ell\ge5$ dividing both Lloyd roots divides $r_1+r_2-kq(q-1)/2=3$ (\autoref{propk}). We have $\delta\ge2$ by \autoref{param}. By \autoref{propk}, $\delta\le\sqrt{kq}\le kq$ and therefore $4r_1=kq(q-1)-2\delta+6>kq(q-3)>8q$, so that $R_i\ge r_1/2>q$ for $i=1,2$. Hence each of the pairwise coprime numbers $R_1$, $R_2$, $\delta$ is divisible by at least one, and therefore by exactly one, of the three primes. After renumbering, $R_1=\ell_1^{u_1}$, $R_2=\ell_2^{u_2}$ and $\delta=\ell_3^w$. From $\ell_i^{u_i}>q>\ell_i^{a_i}$ we get $u_i>a_i$ for $i=1,2$, and $\ell_3^{2w}=\delta^2\ge q>\ell_3^{a_3}$ (\autoref{propk}) gives $2w>a_3$.

\ref{threea} Let $i\in\{1,2\}$ and $\ell:=\ell_i$. In $\ZZ_\ell$ the polynomial $qX^2-2X+6-q$ has the roots $\theta$ and $\theta':=2/q-\theta$, and $v_\ell(\theta')=-a_i$. By \autoref{param}, $4r_1=q(\delta-\theta)(\delta-\theta')$ and $4r_2=q(\delta+\theta)(\delta+\theta')$. Since $v_\ell(q(\delta\pm\theta'))=0$, we obtain $v_\ell(r_1)=v_\ell(\delta-\theta)$ and $v_\ell(r_2)=v_\ell(\delta+\theta)$, which is the first claim. The second claim follows from $v_\ell(\theta-3)=a_i<u_i$.

\ref{threeb} We have $v_{\ell_i}(r_1r_2)=u_i>a_i$. If $v_{\ell_i}(k+8)\ne a_i$, then \autoref{corval}\ref{valunb} gives $u_i=\min\{a_i,v_{\ell_i}(k+8)\}\le a_i$, a contradiction. Hence $v_{\ell_i}(k+8)=a_i$, and \autoref{corval}\ref{valbal} shows that $\ell_i^{a_i+1}$ divides $k+8+32q$.

\ref{threec} By \autoref{propk}, $k-1=kq-\delta^2$. Since $\ell_3$ divides $q$ and $\delta$, it divides $k-1$ and therefore not $k$. Hence $v_{\ell_3}(kq)=a_3<2w=v_{\ell_3}(\delta^2)$ and $v_{\ell_3}(k-1)=a_3$, so $k=1+t\ell_3^{a_3}$ with a positive integer $t$ not divisible by $\ell_3$. Now $\delta^2=k(q-1)+1=q+t\ell_3^{a_3}(q-1)=\ell_3^{a_3}\bigl(m+t(q-1)\bigr)$.
\end{proof}

In the situation of \autoref{propthree}, $m$ divides $k+8=t\ell_3^{a_3}+9$ by \ref{threeb}, and reducing \ref{threec} modulo powers of $\ell_3$ gives $t\equiv m\pmod{\ell_3^{\min\{a_3,2w-a_3\}}}$. Since $\ell_3\nmid r_1r_2$, \autoref{corlevels}\ref{levelsa} shows that $u_1>3a_1$ or $u_2>3a_2$, and that $u_1>4a_1$ or $u_2>4a_2$ if $q\ge1923$. By \ref{threea}, the residue class of $\delta$ modulo $\ell_1^{u_1}\ell_2^{u_2}=r_1r_2/2$ is determined by $q$, $u_1$ and $u_2$. On the other hand, $\delta^4\le k^2q^2$ and $16r_1r_2>k^2q^2(q-1)^2$ by \eqref{eqprodk}, so $\delta<(\ell_1^{u_1}\ell_2^{u_2})^{1/4}$.

\section{Finiteness}\label{secfin}

Note that $k=4(n-2)/q^2$, so bounding $k$ means bounding the length relative to $q^2$.

\begin{Thm}\label{thmfixk}
For every $k\ge1$ there are only finitely many pairs $(q,n)$ with $q\ge2$ and $n\ge3$ such that $4(n-2)=kq^2$ and there is a perfect $2$-code of length $n$ over an alphabet of size $q$. They can be determined effectively.
\end{Thm}
\begin{proof}
Let $Q(t):=(t^2-1)^2+k(t^2-2t+5)$. Using $k(q-1)=\delta^2-1$ and $kq=\delta^2-1+k$ in \autoref{propk}, we obtain $4kr_1=Q(\delta)$ and $4kr_2=Q(-\delta)$. Let $S_k$ be the set of primes dividing $2(k+8)$. By \autoref{corval}, $r_1$ and $r_2$ are $S_k$-units, and $S_k$ depends only on $k$. Let $g:=\gcd(r_1,r_2)$. Then $g\mid\delta$, and since $Q(\delta)\equiv1+5k\pmod{\delta}$ and $g\mid4kr_1=Q(\delta)$, we get $g\mid5k+1$. Let $x:=r_2/g$ and $y:=r_1/g$. Since $(\delta^2-1)^2\le Q(\delta)=4kr_1$, we have $\delta\le\sqrt3(kr_1)^{1/4}$ and therefore
\[0<\log\frac{x}{y}<\frac{x-y}{y}=\frac{\delta}{r_1}\le\sqrt3\,k^{1/4}r_1^{-3/4}\le\sqrt3\,k^{1/4}y^{-3/4}.\]
The left-hand side is a linear form in the logarithms of the primes in $S_k$ whose coefficients are bounded by $\log(xy)/\log2$. Matveev's theorem bounds it from below by $(\log(xy))^{-C}$ with an effective constant $C$ depending only on $S_k$. Since $x<2y$ unless $r_1\le3^{2/3}k^{1/3}$ (if $x\ge2y$, then $r_1\le\delta\le\sqrt3(kr_1)^{1/4}$), this bounds $y$ effectively. Then $r_1=gy\le(5k+1)y$, $\delta\le\sqrt3(kr_1)^{1/4}$ and $q=1+(\delta^2-1)/k$ are bounded as well.
\end{proof}

The same argument, applied with $\log(r_2/r_1)<(6/(qr_1))^{1/2}$ instead of the bound in terms of $k$, gives an explicit inequality valid for all $q$ and $k$ simultaneously.

\begin{Thm}\label{thmuniform}
Let $q\ge6$, let $S'$ be the set of prime divisors of $2r_1r_2$, $s:=\lvert S'\rvert$ and $\Pi:=\prod_{\ell\in S'}\log\ell$. Then every odd prime in $S'$ divides $\gcd(q,k+8)$, and
\[\log\frac{kq^2(q-1)}{30}<2.8\cdot30^{s+3}s^{4.5}\,\Pi\,\Bigl(1+\log\frac{\log(kq^2)}{\log2}\Bigr).\]
\end{Thm}
\begin{proof}
The first claim is \autoref{corval}. Write $r_2/r_1=\prod_{\ell\in S'}\ell^{b_\ell}$ and $B:=\max_\ell\lvert b_\ell\rvert$. Since $\delta^2=k(q-1)+1\le kq$ and $q\ge6$, \autoref{propk} gives $r_1\ge(kq(q-1)-2\sqrt{kq})/4\ge kq(q-1)/5$ and $r_2<kq^2/2$, so $B\le\log r_2/\log2<\log(kq^2)/\log2$. By \autoref{propbennett}, $0<r_2/r_1-1=\delta/r_1<(6/(qr_1))^{1/2}$. On the other hand, \cite[Theorem~9.4]{BMS} with $D=1$ and $A_\ell=\log\ell$ gives $\log(r_2/r_1-1)>-1.4\cdot30^{s+3}s^{4.5}(1+\log B)\Pi$. Comparing the two bounds and using $qr_1/6\ge kq^2(q-1)/30$ gives the claim.
\end{proof}

\begin{Cor}\label{coruniform}
For every $\varepsilon>0$ there is an effectively computable constant $c_\varepsilon$ such that every perfect $2$-code of length $n\ge3$ over an alphabet of size $q\ge6$ satisfies
\[\log(kq)<c_\varepsilon\gcd(q,k+8)^\varepsilon\le c_\varepsilon\min\{q,k+8\}^\varepsilon.\]
In particular, $q<\exp(c_\varepsilon(k+8)^\varepsilon)$ and $n<\exp(2c_\varepsilon q^\varepsilon)$. Moreover, for every $A>0$ there is an effectively computable $q_A$ such that $n>q^2(\log q)^A$ whenever $q\ge q_A$. Finally, if $P(q)$ denotes the largest prime factor of $q$, then
\[\log\log q\le(1+o(1))\,\frac{P(q)\log\log P(q)}{\log P(q)}\qquad(q\to\infty).\]
\end{Cor}
\begin{proof}
For an integer $m\ge2$ let $\omega(m)$ be the number of prime divisors of $m$ and
\[\Omega(m):=30^{\omega(m)}\omega(m)^{4.5}\prod_{\ell\mid m}\log\ell.\]
We first show that for every $\varepsilon>0$ there is an effectively computable $C_\varepsilon$ with $\Omega(m)\le C_\varepsilon m^\varepsilon$ for all $m\ge2$. Let $s:=\omega(m)$ and $L:=\log m$. By the inequality of arithmetic and geometric means, $\prod_{\ell\mid m}\log\ell\le(L/s)^s$, so $\log\Omega(m)\le L\,\phi(s/L)+4.5\log s$ with $\phi(t):=t\log(30/t)$. Since $\phi$ is increasing on $(0,30/e)$ and $\phi(t)\to0$ for $t\to0$, there is $t_\varepsilon>0$ with $\phi(t)\le\varepsilon/2$ for $0<t\le t_\varepsilon$. If $s\le t_\varepsilon L$, then $\Omega(m)\le s^{4.5}m^{\varepsilon/2}$ with $s\le L/\log2$. If $s>t_\varepsilon L$, then $s!\le m$, since the $i$-th smallest prime divisor of $m$ is at least $i+1$, and therefore $s\log(s/e)\le L<s/t_\varepsilon$. Hence $s$ and $L$ are bounded in terms of $\varepsilon$, and the claim follows.

Let $G:=\gcd(q,k+8)$. By \autoref{thmuniform}, $S'$ is contained in the set of prime divisors of $2G$. Since $\log\ell>1$ for odd $\ell$ and $30^ss^{4.5}$ increases with $s$, we get $30^ss^{4.5}\Pi\le\Omega(2G)$. Let $Y:=\log(kq^2)$ and $a:=75600\,\Omega(2G)$, so that $a\ge75600\cdot30\log2>10^6$. As $q-1\ge5$, \autoref{thmuniform} gives $Y-\log6<a\bigl(1+\log(Y/\log2)\bigr)$. The function $Y-a\bigl(1+\log(Y/\log2)\bigr)-\log6$ is increasing for $Y\ge a$ and positive at $Y=4a\log a$, hence $\log(kq)\le Y<4a\log a$. Together with $\Omega(2G)\le C_\varepsilon(2G)^{\varepsilon/2}$ this gives the first claim, and $G\le\min\{q,k+8\}$ since $G$ divides $q$ and $k+8$. Since $n=2+kq^2/4\le(kq)^2$, the first claim implies $\log n<2c_\varepsilon q^\varepsilon$. For the lower bound on $n$, let $\varepsilon:=1/(A+1)$. Then $k+8>(\log q/c_\varepsilon)^{A+1}$, which is larger than $4(\log q)^A+8$ for all sufficiently large $q$, and then $n-2=kq^2/4>q^2(\log q)^A$.

For the bound in terms of $y:=P(q)$, let $m_y$ be the product of all primes up to $y$, and $\pi(y)$ their number. Every prime divisor of $2G$ is at most $y$, so the argument above gives $\Omega(2G)\le\Omega(m_y)=30^{\pi(y)}\pi(y)^{4.5}\prod_{p\le y}\log p$. Hence $\log\log q\le\log(4a\log a)$ with $a=75600\,\Omega(m_y)$, and $\log\Omega(m_y)\le\pi(y)\bigl(\log30+\log\log y\bigr)+4.5\log\pi(y)$. The prime number theorem gives $\pi(y)\sim y/\log y$, and the claim follows since $q\to\infty$ forces $y\to\infty$ by the same inequality.
\end{proof}

Equivalently, $\gcd(q,k+8)>(\log(kq)/c_\varepsilon)^{1/\varepsilon}$, so the primes that can divide the Lloyd roots have a large product.

\begin{Thm}\label{thmabc}
Suppose that $q\ge10$, and let $g:=\gcd(r_1,r_2)$. Then $(a,b,c):=(r_1/g,\delta/g,r_2/g)$ is a triple of coprime positive integers with $a+b=c$ and
\[c>0.0018\operatorname{rad}(abc)^{3/2}.\]
In particular, if the $abc$ conjecture holds for some $\varepsilon<1/2$, then there are only finitely many $q$ for which a perfect $2$-code of length $n\ge3$ over an alphabet of size $q$ exists.
\end{Thm}
\begin{proof}
Clearly $a+b=c$, and $a,b,c$ are coprime. By \autoref{corval}, every prime divisor of $r_1r_2$ is $2$ or divides $G:=\gcd(q,k+8)$, so $\operatorname{rad}(abc)\le2Gb\le2\min\{q,k+8\}\,\delta/g$. By \autoref{propk}, $4r_2=q(\delta^2-1)+2\delta+6>\frac34q\delta^2$, hence $c>3q\delta^2/(16g)$.

If $k+8\le q$, then $\operatorname{rad}(abc)\le18k\delta/g<18\delta^3/((q-1)g)$, since $k<\delta^2/(q-1)$. Moreover $\delta^2=k(q-1)+1\le(q-8)(q-1)+1<q^2$. Hence
\[\frac{c}{\operatorname{rad}(abc)^{3/2}}>\frac{3q\delta^2}{16g}\cdot\frac{(q-1)^{3/2}g^{3/2}}{18^{3/2}\delta^{9/2}}\ge\frac{3q(q-1)^{3/2}}{16\cdot18^{3/2}\,q^{5/2}}>0.0018.\]
If $k+8>q$, then $\delta^2\ge(q-7)(q-1)+1\ge q^2/4$ and $\operatorname{rad}(abc)\le2q\delta/g$, hence
\[\frac{c}{\operatorname{rad}(abc)^{3/2}}>\frac{3q\delta^2}{16g}\cdot\frac{g^{3/2}}{2^{3/2}q^{3/2}\delta^{3/2}}\ge\frac{3\delta^{1/2}}{16\cdot2^{3/2}q^{1/2}}>0.04.\]
If the $abc$ conjecture holds for some $\varepsilon<1/2$, then $c\ll_\varepsilon\operatorname{rad}(abc)^{1+\varepsilon}$, so $\operatorname{rad}(abc)$ and hence $c$ are bounded. Since $g\le\delta$ and $\delta\ge\sqrt q$ (\autoref{propk}), we have $c>3q\delta/16\ge3q^{3/2}/16$, so $q$ is bounded as well.
\end{proof}

The proof uses $q\le\delta^2$, which comes from the integrality of $n$, and the restriction of the prime factors of $r_1r_2$ to those of $\gcd(q,k+8)$. Thus every perfect $2$-code would produce an $abc$ triple of quality at least $3/2-O(1/\log\operatorname{rad}(abc))$. If $\gcd(q,6)=1$, \autoref{thmrad} gives more: then $g=1$, and $r_1$, $\delta$, $r_2$ are $2q$-units, so $\operatorname{rad}(abc)\le2q$ and $c=r_2>3q\delta^2/16\ge3q^2/16>0.046\operatorname{rad}(abc)^2$, a triple of quality at least $2-O(1/\log\operatorname{rad}(abc))$. For comparison, the best known $abc$ triple, $2+3^{10}\cdot109=23^5$ found by Reyssat, has quality $1.6299$.

\begin{Rem}\label{remobstruction}
By \autoref{thmrad}, a perfect $2$-code yields a solution of the $S$-unit equation $r_1+\delta=r_2$ whose three terms are supported, apart from the primes $2$ and $3$, on disjoint sets of primes of $q$. If $q$ has two prime factors, there is no room for such a solution (\autoref{thmtwo}). If $q$ has exactly three prime factors $\ell_1,\ell_2,\ell_3\ge5$, then $r_1$, $r_2$ and $\delta$ are, up to a factor $2$, powers of $\ell_1$, $\ell_2$ and $\ell_3$ in some order, and one is led to the equation $2^{e_1}\ell_1^{u_1}+\ell_3^w=2^{e_2}\ell_2^{u_2}$ with $e_1+e_2=1$ and unknown exponents (\autoref{propthree}). Lower bounds for linear forms in logarithms contain the product of the logarithms of the primes involved, which is too large compared with the upper bound $\log(r_2/r_1)<(6/(qr_1))^{1/2}$, so \autoref{thmuniform} does not bound $q$. Similarly, \autoref{thmlevels} forces a prime power $\ell^a\parallel q$ with $v_\ell(r_1r_2)>Ta$, but the primes of $q$ dividing $\delta$, or none of $r_1$, $r_2$, $\delta$, prevent an argument that treats all primes of $q$ simultaneously.
\end{Rem}

\section{Computations}\label{seccomp}

All computations were done with PARI/GP using $308$ significant digits. The scripts \texttt{lloydroots.gp}, \texttt{thm4smooth.gp}, \texttt{thm4check.gp} and \texttt{fixedk.gp} are available as ancillary files.

\begin{Prop}\label{propclose}
Let $q\ge6$, $g:=\gcd(r_1,r_2)$, $x:=r_2/g$ and $y:=r_1/g$. Let $H$ be the maximum of $\lvert v_\ell(x/y)\rvert\log\ell$ over all $\ell\in S$. Then:
\begin{enumerate}[(a)]
\item\label{closeb} $q(x-y)^2<6y$ and $x<2y$.
\item\label{closec} $(x-y)/y<\sqrt{12/q}\,e^{-H/2}$.
\item\label{closed} $g$ is the positive root of $q(x-y)^2X^2-2(x+y)X+6-q$.
\end{enumerate}
\end{Prop}
\begin{proof}
By \autoref{propbennett}, $g(x-y)<(6gy/q)^{1/2}$, so $qg(x-y)^2<6y$, which gives the first claim of \ref{closeb}. The second follows, since $x-y<y^{1/2}\le y$. Since $x$ and $y$ are coprime, the largest prime power $e^H$ occurring in $x/y$ divides $x$ or $y$. Hence $2y>x\ge e^H$ or $y\ge e^H$, and in both cases $(x-y)/y<(6/(qy))^{1/2}<\sqrt{12/q}\,e^{-H/2}$. Part~\ref{closed} is the third identity of \autoref{param} with $r_2-r_1=g(x-y)$ and $r_1+r_2=g(x+y)$.
\end{proof}

For fixed $q$ we determine all coprime $S$-units $x>y$ with \autoref{propclose}\ref{closeb} and \ref{closec} as follows. Write $S=\{\ell_1,\ldots,\ell_s\}$ with $\ell_1<\cdots<\ell_s$, and let $e_\ell:=v_\ell(x/y)$, $E:=\max\lvert e_\ell\rvert$, $c:=\sqrt{12/q}$ and $\Lambda:=\log(x/y)=\sum e_\ell\log\ell$.
\begin{enumerate}[(1)]
\item \emph{Initial bound.} By Matveev's theorem in the form of Bugeaud--Mignotte--Siksek~\cite[Theorem~9.4]{BMS}, $\log((x-y)/y)>-1.4\cdot30^{s+3}s^{4.5}(1+\log E)\prod_{\ell\in S}\log\ell$. Together with \autoref{propclose}\ref{closec} and $H\ge E\log2$ this bounds $E$.
\item \emph{Reduction.} Let $E\le E_0$ and $C>0$. Let $\Gamma$ be the lattice spanned by the columns of the $s\times s$ matrix whose first $s-1$ rows are $(I_{s-1},0)$ and whose last row is $(\lfloor C\log\ell_1\rceil,\ldots,\lfloor C\log\ell_s\rceil)$. If $\lambda$ is the length of the first vector of an LLL-reduced basis of $\Gamma$ divided by $2^{(s-1)/2}$ and $\tau:=(\lambda^2-(s-1)E_0^2)^{1/2}>sE_0/2$, then $C\Lambda\ge\tau-sE_0/2$. Hence $H<2\log\bigl(cC/(\tau-sE_0/2)\bigr)$. This step is iterated with $E_0:=\lfloor H/\log2\rfloor$ until the bound stops decreasing by more than $1/2$.
\item \emph{Enumeration.} Let $H_f$ be the final bound. For $h=1,\ldots,\lceil H_f\rceil$, every solution with $h-1<H\le h$ satisfies $\lvert e_\ell\rvert\log\ell\le h$ and $\Lambda<ce^{-(h-1)/2}$. With $w_\ell:=\lfloor100\log\ell\rceil$, $M:=100h$ and $C:=e^{(h-1)/2}M/c$, the vector $(w_{\ell_1}e_{\ell_1},\ldots,w_{\ell_{s-1}}e_{\ell_{s-1}},\sum_\ell\lfloor C\log\ell\rceil e_\ell)$ lies in the lattice defined as in step~(2) with $I_{s-1}$ replaced by $\diag(w_{\ell_1},\ldots,w_{\ell_{s-1}})$, and its squared length is at most $(s-1)(100.73h)^2+(M+\tfrac{h}{2}\sum_\ell1/\log\ell)^2$. All vectors of this lattice of at most this length are found with the Fincke--Pohst algorithm.
\item For each pair $(x,y)$ obtained in this way, we test \autoref{propclose}\ref{closeb} and \ref{closed}, then whether $gx,gy$ are $S$-units satisfying \eqref{eqreuvers}, then \eqref{eqsum}, and finally the sphere packing condition.
\end{enumerate}
As a check, we also ran a second version which replaces step~(3) by a complete list of all coprime pairs of $S$-units whose prime powers are at most $e^{H_f}$. Both versions agree for all $q\le1154$. For $q\in\{6,10,15,30,66,105,210,1001,2310,4290,30030\}$ (with $2\le s\le6$) we compared the pairs from step~(3) with a direct search over all $S$-units up to $10^{13}$ (up to $10^{11}$ for $s\ge5$), and the two sets of pairs coincide.

\begin{Thm}\label{allq}
Let $6\le q\le10^7$. The only triples $(q,r_1,r_2)$ satisfying \eqref{eqreuvers}, \autoref{propbennett} and $\delta\ge2$ with $S$-units $r_1,r_2$ are $(10,8,10)$ and $\bigl((3^t-3)/2,3^t-3,3^t\bigr)$ for $3\le t\le15$. None of them satisfies \eqref{eqsum} with an integer $n$. Consequently, there is no perfect $2$-code of length $n\ge3$ over an alphabet of size $q$ for $6\le q\le10^7$.
\end{Thm}

For each of the $9999995$ values of $q$, the final bound satisfies $H_f\le131$, at most $245399$ lattice points occur, and the computation takes less than $1.6$ seconds.

For alphabet sizes with small prime factors we proceed as in the proof of~\cite[Theorem~4]{Bennett}. By \autoref{propclose}\ref{closeb}, a perfect $2$-code of length $n\ge3$ over an alphabet of size $q\ge6$ with all prime factors at most $P_0$ yields coprime $P_0$-smooth numbers $x>y$ with $(x-y)^2<y$. We determine all such pairs by steps (1)--(3) above, with $S$ the set of primes up to $P_0$ and $c=\sqrt2$. For each pair and each $g$ with $g(x-y)^2<y$ whose prime factors are at most $3$ (an odd prime dividing both roots divides $q$ and hence $r_1+r_2-kq(q-1)/2=3$ by \autoref{propk}), we compute $q$ from $q(g^2(x-y)^2-1)=2g(x+y)-6$ and test integrality, the prime factors of $q$, whether $gx$ and $gy$ are $S$-units, and \eqref{eqsum}.
\begin{center}
\begin{tabular}{rrrrr}
$P_0$&$H_f$&lattice points&coprime pairs&integral $q$\\\hline
$13$&$89$&$721818$&$598$&$61$\\
$17$&$113$&$11872049$&$1645$&$99$\\
$19$&$144$&$221212287$&$4352$&$156$
\end{tabular}
\end{center}
In all three cases exactly six triples pass the tests before \eqref{eqsum}, namely $q=10$ and $q=(3^t-3)/2$ for $3\le t\le7$, and all of them violate \eqref{eqsum}. For $P_0=13$, a direct search over all $13$-smooth numbers up to $10^{22}$ gives the same $598$ pairs.

\begin{Thm}\label{thmsmooth}
There is no perfect $2$-code of length $n\ge3$ over an alphabet of size $q\ge6$ whose prime factors are all at most $19$.
\end{Thm}

For bounded $k$ we make the proof of \autoref{thmfixk} explicit. Fix $k$, let $S_k'$ be the set of primes dividing $6(k+8)$, and let $x$, $y$ be as in that proof. If $x<2y$, then $(x-y)/y<\sqrt3\,2^{3/4}k^{1/4}e^{-3H/4}$ with $H$ as in \autoref{propclose}, so steps (1)--(3) above apply with $S=S_k'$, $c=\sqrt3\,2^{3/4}k^{1/4}$ and the exponent $3/4$ in place of $1/2$. For each pair $(x,y)$ found and each divisor $g$ of $5k+1$ whose prime factors are at most $3$ (the candidates for $\gcd(r_1,r_2)$), we test whether $\delta:=g(x-y)$ satisfies $k\mid\delta^2-1$, $4kgy=Q(\delta)$ and $4kgx=Q(-\delta)$, and then the remaining conditions. The case $x\ge2y$ forces $r_1\le3^{2/3}k^{1/3}<5.3k^{1/3}$ (see the proof of \autoref{thmfixk}), and there we test all $\delta\le(1+2(5.3k^{4/3})^{1/2})^{1/2}$ directly. For $k\in\{1,2,7,12,22,35,112,202,2302\}$ we compared the pairs from step~(3) with a direct search over all $S_k'$-units up to $10^{15}$ (up to $10^{12}$ for $k=2302$), and the two sets coincide. The script is attached as \texttt{fixedk.gp}.

\begin{Thm}\label{thmsmallk}
Let $1\le k\le400$. The only pairs $(q,n)$ with $q\ge2$, $n\ge3$ and $4(n-2)=kq^2$ that satisfy Lloyd's theorem and the sphere packing condition are $(q,n)=(2,5)$, with $k=3$, and $(q,n)=(3,11)$, with $k=4$. In particular, there is no perfect $2$-code over an alphabet of size $q\ge4$ with $3\le n\le100q^2+2$.
\end{Thm}

\section*{Acknowledgment}
This paper, including the proofs and the computations, was written by the AI models Claude Opus~5.5 and Claude Fable~5.2 (Anthropic) at the request of the author.

\end{document}